\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finite axiomatizability and variable bounds in the equational theory of Hilbert lattices},pdfauthor={Joaquim Reizi Higuchi}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\HSP}{HSP}
\DeclareMathOperator{\graph}{graph}
\DeclareMathOperator{\Fwd}{Fwd}
\DeclareMathOperator{\Bwd}{Bwd}
\DeclareMathOperator{\Span}{span}

\numberwithin{equation}{section}

\title[Finite axiomatizability and variable bounds in Hilbert lattices]{Finite axiomatizability and variable bounds in the equational theory of Hilbert lattices}

\author{Joaquim Reizi Higuchi}
\address{The Open University of Japan, Chiba, Japan}
\urladdr{https://orcid.org/0009-0006-1392-3770}


\begin{document}

\begin{abstract}
Given an equational theory $T$, we ask for which $k \ge 1$ the $k$-variable fragment $T^{(k)}$ is entailed by a finite subset of $T$, with no bound on the number of variables in the axioms. We determine the exact threshold uniformly for every equational theory $T$ between the common equational theory $T_{\mathrm{all}}$ of all real and complex Hilbert lattices and the common equational theory $T_{\mathrm{fin}}$ of all finite-dimensional real Hilbert lattices; in particular, this includes the equational theory of the closed-subspace lattice $\mathcal{L}(H)$ of any infinite-dimensional real or complex Hilbert space $H$. For every such $T$, the fragment $T^{(k)}$ is entailed by a finite subset of $T$ if and only if $k \le 2$, and when $k \le 2$ a finite subset of $T^{(k)}$ already suffices.

More precisely, we construct a computable sequence $(e_h)_{h \ge 1}$ of three-variable identities in $T_{\mathrm{all}}$ such that every finite subset of $T_{\mathrm{fin}}$ entails at most finitely many of the $e_h$, with failures witnessed by three-generated modular ortholattices with decidable word problem. We also obtain an algorithm that, given any finite set $\Delta$ of identities, either exhibits a real algebraic Gram-matrix witness that some member of $\Delta$ fails in a finite-dimensional real Hilbert lattice or outputs an identity $e_h \in T_{\mathrm{all}}^{(3)}$ together with an explicit three-generated modular ortholattice satisfying $\Delta$ and violating $e_h$.

The proof pairs a quantitative transfer theorem for $T_{\mathrm{fin}}$, derived from the Positivstellensatz and Pfister's theorem on sums of squares, with an effective three-variable translation preserving finite-dimensional countermodels over anisotropic spaces. A matrix encoding of a closed tangent walk reduces the dimension needed to violate a Godowski law of length $L$ from linear to $O(\sqrt{L})$, keeping it below the linear level bound of the ground field. Without a variable bound, the Godowski laws already witness non-entailment in modular ortholattices of height three.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Finite axiomatizability of variable fragments}
Let $T$ be an equational theory in a finite algebraic signature, and for $k \ge 1$ let $T^{(k)}$ denote the set of identities in $T$ involving at most $k$ distinct variables. A natural refinement of the finite basis problem asks:
\begin{quote}
For which integers $k \ge 1$ does there exist a finite set $\Delta \subseteq T$ such that $\Delta \models T^{(k)}$?
\end{quote}
Here $\models$ denotes standard equational entailment over all algebras of the signature, with no restriction on the number of variables occurring in $\Delta$. By Birkhoff's completeness theorem for equational logic~\cite{Bir35}, $\Delta \models T^{(k)}$ holds if and only if every identity in $T^{(k)}$ is derivable from $\Delta$ in equational logic.

If $T$ is finitely based, then every fragment $T^{(k)}$ is entailed by a finite subset of $T$. A negative answer for a single small $k$ therefore strengthens non-finite-basability: even allowing finitely many axioms in arbitrarily many variables does not suffice to derive the $k$-variable consequences of $T$.

In this paper we determine the exact variable threshold for the equational theories of Hilbert lattices.

\subsection{Main results}
We work in the signature $(0, 1, \wedge, \vee, {}^\perp)$ of ortholattices; an inequality $s \le t$ abbreviates the identity $s \wedge t = s$. For a real or complex Hilbert space $H$, let $\mathcal{L}(H)$ be the ortholattice of closed subspaces of $H$ under $U \wedge V = U \cap V$, $U \vee V = \overline{U + V}$, orthogonal complement $U^\perp$, and bounds $0 = \{0\}$ and $1 = H$. Write $\Id(L)$ for the set of identities valid in an ortholattice $L$, and set
\[
T_{\mathrm{all}} = \bigcap_{H} \Id(\mathcal{L}(H)), \qquad T_{\mathrm{fin}} = \bigcap_{n \ge 1} \Id(\mathcal{L}(\mathbb{R}^n)),
\]
where $H$ ranges over all real and complex Hilbert spaces (finite- or infinite-dimensional). As shown in Section~\ref{sec:transfer}, every infinite-dimensional real or complex Hilbert space $H$ satisfies $T_{\mathrm{all}} \subseteq \Id(\mathcal{L}(H)) \subseteq T_{\mathrm{fin}}$.

Our main theorem gives a uniform classification across the entire interval $[T_{\mathrm{all}}, T_{\mathrm{fin}}]$.

\begin{theorem}\label{thm:main}
Let $T$ be an equational theory satisfying $T_{\mathrm{all}} \subseteq T \subseteq T_{\mathrm{fin}}$. For every integer $k \ge 1$, the following are equivalent:
\begin{enumerate}
\item[(i)] there exists a finite set $\Delta \subseteq T$ such that $\Delta \models T^{(k)}$;
\item[(ii)] there exists a finite set $\Delta \subseteq T^{(k)}$ such that $\Delta \models T^{(k)}$;
\item[(iii)] $k \le 2$.
\end{enumerate}
Moreover, there exists a computable sequence $(e_h)_{h \ge 1}$ of three-variable identities in $T_{\mathrm{all}}$ with the following property: for every finite $\Delta \subseteq T_{\mathrm{fin}}$ and all sufficiently large $h$, there is a three-generated modular ortholattice $M_h$ that satisfies $\Delta$ and violates $e_h$. The lattice $M_h$ can be chosen as a subortholattice of $\mathcal{L}(K^D)$ with the standard dot product, for an explicit finitely generated extension $K/\mathbb{Q}$ and $D < \infty$; in particular, $M_h$ has a decidable word problem on its three generators. Its cardinality is necessarily countably infinite, and it cannot be generated by fewer than three elements (Corollary~\ref{cor:infinite}).
\end{theorem}

Because the countermodels $M_h$ are modular ortholattices, the failure of entailment in Theorem~\ref{thm:main} holds equally in unrestricted equational logic and relative to the variety of ortholattices or modular ortholattices (and indeed relative to any set of identities valid in all anisotropic lattices $\mathcal{L}(K^D)$; see Remark~\ref{rem:enlarge}). In the language of varieties, if $\mathcal{V}_H = \HSP(\mathcal{L}(H))$ for an infinite-dimensional Hilbert space $H$, then for every finite $\Delta \subseteq \Id(\mathcal{V}_H)$ there is a three-generated modular ortholattice in $\Mod(\Delta) \setminus \mathcal{V}_H$ separated from $\mathcal{V}_H$ by $e_h$.

Combining the witness characterization of $T_{\mathrm{fin}}$ with the effective construction of $M_h$ yields a total separation procedure.

\begin{theorem}\label{thm:separation}
There is an algorithm that, given a finite set $\Delta$ of identities in the signature $(0, 1, \wedge, \vee, {}^\perp)$, halts and outputs one of the following:
\begin{enumerate}
\item[(a)] an identity $e \in \Delta$ together with a real algebraic Gram-matrix witness showing that $e$ fails in $\mathcal{L}(\mathbb{R}^N)$, where $N$ is the number of subterm occurrences in the associated witness term of $e$; or
\item[(b)] an identity $e_h \in T_{\mathrm{all}}^{(3)}$ together with explicit finite bases over a finitely generated extension $K/\mathbb{Q}$ for three subspaces generating a modular ortholattice $M_h \le \mathcal{L}(K^D)$ such that $M_h \models \Delta$ and $M_h \not\models e_h$.
\end{enumerate}
Outcome~(b) occurs if and only if $\Delta \subseteq T_{\mathrm{fin}}$.
\end{theorem}

If one does not restrict the number of variables, the countermodels can be chosen of height three, violating a whole tail of the classical Godowski laws $G_L$ recalled in~\eqref{eq:godowski}. Height three is optimal because every nontrivial finitely generated subortholattice of an ortholattice of height at most two embeds into $\mathcal{L}(\mathbb{R}^2)$ and therefore satisfies $T_{\mathrm{all}}$ (and indeed all identities of $\mathcal{L}(\mathbb{R}^2)$). The trivial ortholattice satisfies every identity.

\begin{theorem}\label{thm:height3}
For every finite set $\Delta \subseteq T_{\mathrm{fin}}$, there exist a finitely generated field extension $K/\mathbb{Q}$ and an integer $L_0$ such that the subspace lattice $\mathcal{L}(K^3)$, with orthogonality given by the standard dot product, is a modular ortholattice of height three satisfying $\Delta$ and violating $G_L$ for every $L \ge L_0$.
\end{theorem}

Finally, iterating the effective construction in Theorem~\ref{thm:main} produces an explicit descending chain of varieties of modular ortholattices generated by three-variable identities. Write $\mathsf{MOL}(\Gamma)$ for the variety of modular ortholattices satisfying $\Gamma$.

\begin{corollary}\label{cor:chain}
There exists a computable sequence $(f_n)_{n \ge 1}$ of three-variable identities in $T_{\mathrm{all}}$ such that
\[
\mathsf{MOL} \supsetneq \mathsf{MOL}(f_1) \supsetneq \mathsf{MOL}(f_1, f_2) \supsetneq \cdots.
\]
\end{corollary}

\subsection{Context and related work}
Equational properties of Hilbert lattices beyond orthomodularity have been studied since Godowski~\cite{God81} discovered an infinite sequence of identities valid in all orthomodular lattices with a strongly full set of states. Further families, including generalizations of the orthoarguesian law, were developed by Godowski--Greechie~\cite{GG84}, Mayet~\cite{May85,May86}, and Megill--Pavi\v{c}i\'c~\cite{MP00,MP10}. In particular, Godowski and Greechie~\cite{GG84} exhibited a three-variable identity of Hilbert lattices failing in some orthomodular lattice. For the full equational theory without a variable bound, non-finite-basability also follows from the critical height-three lattices constructed in~\cite{Hig26a}; there the number of variables necessarily grows because every proper subortholattice of those lattices is embeddable in a Hilbert lattice.

Decision problems for Hilbert lattice theories have also received considerable attention: the equational theories of $\mathcal{L}(\mathbb{C}^n)$ ($n < \infty$) and of projection lattices of finite von Neumann factors are decidable~\cite{DHMW05,Her10,HZ16}, whereas quasi-identities for the class of complex Hilbert lattices, with orthogonality in the signature, are undecidable~\cite{Fri21}. A finite-dimensional refutability bound and a decision procedure for the common finite-dimensional equational theory are already due to Herrmann~\cite[Theorem~5.1]{Her10}; see also~\cite[Lemma~5.3, Fact~6.2, and Section~6.6]{Her22} and~\cite{HZ16}. Herrmann's bound uses the number of variable occurrences in an appropriate term $t$ for the equation $t=0$, a sharper syntactic bound than the number of all subterm occurrences used below. We give a direct Gram-matrix formulation to obtain explicit rational Positivstellensatz certificates for quantitative transfer, not to claim the decidability of $T_{\mathrm{fin}}$ as new. The syntactic translation into three variables in Section~\ref{sec:decoder} is a finite-dimensional counterpart of the reduction in~\cite{Hig26b}, adapted to transport countermodels over anisotropic spaces.

The earlier preprint~\cite{Hig26c} established non-entailment for three variables and the sharp threshold. The present paper develops that result into a uniform classification throughout $[T_{\mathrm{all}},T_{\mathrm{fin}}]$, gives a total separation algorithm returning an explicit witness or countermodel, records the height-three countermodels violating a whole tail of Godowski laws, and extracts an effective strictly descending chain of varieties. These formulations and consequences distinguish the present treatment from the earlier shorter presentation; the underlying transfer, dimension compression, and decoding strategy is the same.

The proof of Theorem~\ref{thm:main} balances two asymptotic bounds involving the level $s(K)$ of a field $K$, the least number of squares summing to $-1$. First, a finite set $\Delta \subseteq T_{\mathrm{fin}}$ can fail in $\mathcal{L}(K^D)$ only when $s(K) \le 2CD$ for an effectively computable constant $C$ depending only on $\Delta$ (Theorem~\ref{thm:transfer}). Second, we construct a field $K$ with $s(K) \ge \frac{L}{2} - 2$ over which $\mathcal{L}(K^3)$ violates the Godowski law $G_L$; this yields Theorem~\ref{thm:height3}. To rewrite this failure in three variables without losing the asymptotic bound against $2CD$, a naive encoding of the $L$ planes of the walk would require dimension linear in $L$. Instead, we pack the $2L$ coordinates of the walk into a single $m \times m$ matrix with $m \approx \sqrt{2L}$ whose graph is one subspace, recover the planes by lattice terms in six variables and dimension $O(\sqrt{L})$, and then apply a three-variable block-shift translation that multiplies the dimension by $12$.

After fixing notation and background in Section~\ref{sec:prelim}, we establish the finite-dimensional witness equivalence and the quantitative transfer theorem for $T_{\mathrm{fin}}$ in Section~\ref{sec:transfer}. Section~\ref{sec:field} constructs the fields $K_h$ of large finite level, and Section~\ref{sec:godowski} constructs the closed tangent walk and proves Theorem~\ref{thm:height3}. Section~\ref{sec:six} gives the six-subspace $O(\sqrt{L})$ encoding, and Section~\ref{sec:decoder} presents the effective three-variable translation $\tau_r$. Section~\ref{sec:proof-main} constructs $(e_h)$ and proves Theorem~\ref{thm:separation} together with the three-variable half of Theorem~\ref{thm:main}. Section~\ref{sec:twovar} treats the case $k \le 2$ and completes the proof of Theorem~\ref{thm:main}. Finally, Section~\ref{sec:questions} proves Corollary~\ref{cor:chain}, explains why finite modular countermodels are impossible, and records two open questions.

\section{Equational consequence and preliminaries}\label{sec:prelim}

\subsection{Equational consequence}
Throughout, terms are built from variables and the constants $0, 1$ using the binary operations $\wedge, \vee$ and the unary operation ${}^\perp$. An \emph{identity} is a formal equation $a = b$ between terms. For a set $\Delta$ of identities and an identity $e$, we write $\Delta \models e$ if every algebra in the signature $(0, 1, \wedge, \vee, {}^\perp)$ that satisfies all identities in $\Delta$ also satisfies $e$; we write $\Delta \models \Gamma$ if $\Delta \models e$ for every $e \in \Gamma$. By Birkhoff's completeness theorem~\cite{Bir35}, $\Delta \models e$ coincides with derivability of $e$ from $\Delta$ in equational logic.

An \emph{ortholattice} is a bounded lattice equipped with an order-reversing involution ${}^\perp$ satisfying $x \wedge x^\perp = 0$ and $x \vee x^\perp = 1$. An ortholattice is \emph{orthomodular} if it satisfies $x \vee (x^\perp \wedge (x \vee y)) = x \vee y$, and \emph{modular} if $x \le z$ implies $x \vee (y \wedge z) = (x \vee y) \wedge z$. Every modular ortholattice is orthomodular. We write $\mathsf{OML}$ and $\mathsf{MOL}$ for the varieties of orthomodular lattices and modular ortholattices, respectively.

Notice that if $\Delta \models e$ in unrestricted equational logic, then $e$ also follows from $\Delta$ relative to $\mathsf{OML}$ or $\mathsf{MOL}$. Conversely, if some modular ortholattice satisfies $\Delta$ and violates $e$, then $\Delta \not\models e$ both in unrestricted equational logic and relative to $\mathsf{MOL}$.

\subsection{The standard dot product}
Let $K$ be a field of characteristic $0$. Its \emph{level} $s(K)$ is the least positive integer $s$ such that $-1$ is a sum of $s$ squares in $K$, with $s(K) = \infty$ if no such $s$ exists (that is, if $K$ is formally real). For $v, w \in K^D$, let $v \cdot w = \sum_{i=1}^D v_i w_i$ and $q(v) = v \cdot v$; note that $q(v)$ is an element of $K$ and carries no order. If $q(v) = 0$ for some $v \ne 0$, then dividing by the square of a nonzero coordinate expresses $-1$ as a sum of $D - 1$ squares. Hence the dot product on $K^D$ is \emph{anisotropic}, meaning $q(v) \ne 0$ for all $v \ne 0$, whenever $s(K) \ge D$.

Suppose the dot product on $K^D$ is anisotropic. Its restriction to every subspace $U \le K^D$ is then nondegenerate, so $K^D = U \oplus U^\perp$ and $U^{\perp\perp} = U$. Therefore the lattice $\mathcal{L}(K^D)$ of all subspaces, with $U \vee V = U + V$, is a modular ortholattice of height $D$. The same applies to $\mathcal{L}(Z)$ for any finite-dimensional subspace or finite orthogonal sum $Z$ of such spaces, as long as the ambient form is anisotropic. We write $P_U$ for the orthogonal projection onto $U$ along $U^\perp$.

\subsection{Sasaki operations}
In the signature $(0, 1, \wedge, \vee, {}^\perp)$, put
\[
U \to V = U^\perp \vee (U \wedge V), \qquad p_U(V) = U \wedge (U^\perp \vee V).
\]
These are the \emph{Sasaki implication} and the \emph{Sasaki projection}.

\begin{lemma}\label{lem:sasaki}
Let $L$ be $\mathcal{L}(H)$ for a real or complex Hilbert space $H$, or $\mathcal{L}(K^D)$ with anisotropic dot product. Then, for $U, V \in L$ and a vector $w$,
\begin{equation}\label{eq:sasaki}
w \in U \to V \iff P_U w \in V.
\end{equation}
If the ambient space is finite-dimensional, then $p_U(V) = P_U(V)$.
\end{lemma}

\begin{proof}
The subspaces $U^\perp$ and $U \wedge V$ are orthogonal, so their sum is closed and equals $U \to V$. Write $w = (w - P_U w) + P_U w$. If $w = u' + v'$ with $u' \in U^\perp$ and $v' \in U \cap V$, then $P_U w = v'$. This gives~\eqref{eq:sasaki}. For the second claim, $P_U v = v - (v - P_U v) \in U \cap (V + U^\perp)$ for $v \in V$, and conversely $u = v + u'$ with $u \in U$, $u' \in U^\perp$ implies $u = P_U v$.
\end{proof}

\subsection{Sums of squares}
We use two classical results from quadratic form theory. The first is Pfister's theorem~\cite{Pfi65}: if $k$ is a power of $2$, the nonzero elements of $K$ that are sums of $k$ squares form a subgroup of $K^\times$; see also~\cite[Ch.~X]{Lam05}. The second is due to Cassels.

\begin{theorem}[Cassels~\cite{Cas64}]\label{thm:cassels}
The polynomial $x_1^2 + \dots + x_n^2$ is not a sum of $n - 1$ squares in the field $\mathbb{R}(x_1, \dots, x_n)$.
\end{theorem}

\section{Finite-dimensional witnesses and quantitative transfer}\label{sec:transfer}

In this section we give a direct Gram-matrix witness formulation of the known decidability of $T_{\mathrm{fin}}$ and deduce a quantitative transfer theorem to anisotropic spaces over arbitrary fields of characteristic $0$. The dimension bounds of~\cite[Theorem~5.1]{Her10} and~\cite[Lemma~5.3]{Her22} are earlier, sharper syntactic bounds; the Gram formulation here is useful because it also gives the polynomial certificate in Section~\ref{sec:certificate}.

\begin{theorem}\label{thm:transfer}
Let $\Delta \subseteq T_{\mathrm{fin}}$ be a finite set of identities. There exists an integer $C \ge 1$, effectively computable from $\Delta$, such that for every field $K$ of characteristic $0$ and every $D \ge 1$,
\[
s(K) > C \, 2^{\lceil \log_2 D \rceil} \implies \mathcal{L}(K^D) \models \Delta.
\]
\end{theorem}

Note that $k = 2^{\lceil \log_2 D \rceil} \ge D$, so the hypothesis $s(K) > Ck$ implies that the standard dot product on $K^D$ is anisotropic and $\mathcal{L}(K^D)$ is a modular ortholattice.

\subsection{Vector witnesses}
Consider any identity $e$ of the form $a = b$. Let $t$ be the term obtained from $(a \vee b) \wedge (a \wedge b)^\perp$ by pushing complements to the leaves via De Morgan's laws. In any orthomodular lattice, $a \wedge b \le a \vee b$ are equal if and only if $(a \vee b) \wedge (a \wedge b)^\perp = 0$. Hence $e$ fails under an assignment in an orthomodular lattice if and only if $t$ takes a nonzero value.

Regard $t$ as a syntax tree with node set $\mathcal{T}$ (occurrences of subterms) and root $\rho$. Its leaves are labelled by $0$, $1$, a variable $x$, or a complemented variable $x^\perp$. A \emph{witness} for $t$ in a finite-dimensional space $Z$ with an anisotropic symmetric bilinear form is a family of vectors $(v_\nu)_{\nu \in \mathcal{T}}$ in $Z$ with $v_\rho \ne 0$ such that
\begin{enumerate}
\item[(W1)] $v_\nu = v_{\nu'} = v_{\nu''}$ if $\nu$ is a meet with children $\nu', \nu''$;
\item[(W2)] $v_\nu = v_{\nu'} + v_{\nu''}$ if $\nu$ is a join with children $\nu', \nu''$;
\item[(W3)] $v_\nu = 0$ if $\nu$ is a leaf labelled $0$;
\item[(W4)] $v_\mu \cdot v_\nu = 0$ if $\mu$ is a leaf labelled $x$ and $\nu$ is a leaf labelled $x^\perp$, for the same variable $x$.
\end{enumerate}

\begin{lemma}\label{lem:witness}
The term $t$ takes a nonzero value in $\mathcal{L}(Z)$ under some assignment if and only if $t$ has a witness in $Z$.
\end{lemma}

\begin{proof}
Given an assignment and a nonzero vector $v_\rho$ in the value of $t$, choose vectors down the tree, each in the value of its node: repeat the vector at a meet and decompose it at a join, which is possible because joins are sums in finite dimension. Condition~(W4) holds because $v_\mu \in A_x$ and $v_\nu \in A_x^\perp$, where $A_x$ is the value of $x$. Conversely, given a witness, let $A_x$ be the span of all $v_\mu$ with $\mu$ labelled $x$. By~(W4), every $v_\nu$ with $\nu$ labelled $x^\perp$ lies in $A_x^\perp$. By induction from the leaves to the root, each $v_\nu$ lies in the value of $\nu$, so the value of $t$ contains $v_\rho \ne 0$.
\end{proof}

\subsection{The Gram system and finite-dimensional witnesses}
Let $N = |\mathcal{T}|$. Take indeterminates $G_{\mu\nu} = G_{\nu\mu}$ for $\mu, \nu \in \mathcal{T}$ and one additional indeterminate $w$. Conditions~(W1)--(W3) are linear relations $\sum_\nu c_\nu v_\nu = 0$ with integer coefficients. Let $\mathcal{E}$ be the finite set of polynomial equations over $\mathbb{Z}$ consisting of
\begin{itemize}
\item $\sum_\nu c_\nu G_{\nu\mu} = 0$ for each of these linear relations and each $\mu \in \mathcal{T}$;
\item $G_{\mu\nu} = 0$ for each pair $\mu, \nu$ as in~(W4);
\item $w G_{\rho\rho} = 1$.
\end{itemize}
For $\emptyset \ne I \subseteq \mathcal{T}$, let $M_I = \det(G_{\mu\nu})_{\mu,\nu \in I}$. We refer to the system consisting of $\mathcal{E}$ together with the inequalities $M_I \ge 0$ ($\emptyset \ne I \subseteq \mathcal{T}$) as the \emph{Gram system} of $e$.

\begin{lemma}\label{lem:gram-equiv}
Let $e$ be an identity and let $N = |\mathcal{T}|$. The following are equivalent:
\begin{enumerate}
\item[(1)] $e$ fails in $\mathcal{L}(\mathbb{R}^n)$ for some $n \ge 1$ (that is, $e \notin T_{\mathrm{fin}}$);
\item[(2)] $e$ fails in $\mathcal{L}(\mathbb{R}^N)$;
\item[(3)] the Gram system of $e$ has a real solution.
\end{enumerate}
Moreover, whether~(3) holds is effectively decidable, and whenever it holds a solution in the field of real algebraic numbers can be computed.
\end{lemma}

\begin{proof}
$(1) \Rightarrow (3)$: If $e$ fails in $\mathcal{L}(\mathbb{R}^n)$, then by Lemma~\ref{lem:witness} there is a witness $(v_\nu)_{\nu \in \mathcal{T}}$ in $\mathbb{R}^n$. Setting $G_{\mu\nu} = v_\mu \cdot v_\nu$ and $w = q(v_\rho)^{-1}$ satisfies $\mathcal{E}$, and every principal minor $M_I$ is the Gram determinant of $(v_\nu)_{\nu \in I}$, hence nonnegative.

$(3) \Rightarrow (2)$: Given a real solution $(G, w)$ to the Gram system, the real symmetric $N \times N$ matrix $G$ has all principal minors nonnegative and is therefore positive semidefinite. Thus $G$ is the Gram matrix of vectors $(v_\nu)_{\nu \in \mathcal{T}}$ in $\mathbb{R}^N$. For every linear relation $\sum_\nu c_\nu v_\nu = 0$ in~(W1)--(W3), the vector $u = \sum_\nu c_\nu v_\nu$ satisfies $u \cdot v_\mu = 0$ for all $\mu \in \mathcal{T}$, hence $u \cdot u = 0$ and $u = 0$. Moreover, $q(v_\rho) = G_{\rho\rho} \ne 0$. Thus $(v_\nu)$ is a witness for $t$ in $\mathbb{R}^N$, so $e$ fails in $\mathcal{L}(\mathbb{R}^N)$ by Lemma~\ref{lem:witness}.

$(2) \Rightarrow (1)$ is immediate. The final assertion follows from Tarski's quantifier elimination (and cylindrical algebraic decomposition) for the theory of real closed fields~\cite[Ch.~2]{BCR98}: a semialgebraic set defined over $\mathbb{Z}$ is nonempty over $\mathbb{R}$ if and only if it contains a point with real algebraic coordinates, which can be computed explicitly.
\end{proof}

\begin{lemma}\label{lem:inclusion}
For every infinite-dimensional real or complex Hilbert space $H$,
\[
T_{\mathrm{all}} \subseteq \Id(\mathcal{L}(H)) \subseteq T_{\mathrm{fin}}.
\]
\end{lemma}

\begin{proof}
The first inclusion holds by definition. For the second, suppose $e \notin T_{\mathrm{fin}}$. By Lemma~\ref{lem:gram-equiv}, $e$ fails in $\mathcal{L}(\mathbb{R}^N)$ under some assignment $x \mapsto A_x$. If $H$ is complex, the map $A \mapsto A \otimes \mathbb{C}$ from $\mathcal{L}(\mathbb{R}^N)$ to $\mathcal{L}(\mathbb{C}^N)$ is an injective ortholattice homomorphism, so $e$ fails in $\mathcal{L}(\mathbb{C}^N)$ as well. In either case, $e$ fails in $\mathcal{L}(H_0)$ for an $N$-dimensional subspace $H_0 \le H$. Writing $H = H_0 \oplus H_1$, the map $(A, B) \mapsto A \oplus B$ embeds $\mathcal{L}(H_0) \times \mathcal{L}(H_1)$ into $\mathcal{L}(H)$, and $\mathcal{L}(H_0)$ is a homomorphic image of $\mathcal{L}(H_0) \times \mathcal{L}(H_1)$ via the first projection. Thus $e$ fails in $\mathcal{L}(H)$.
\end{proof}

The common equational theories of all finite-dimensional real and all finite-dimensional complex Hilbert lattices coincide, as also follows from~\cite[Fact~6.2]{Her22}. In addition to the complexification used in the proof, the realification of a complex Hilbert space of complex dimension $n$ gives a real Hilbert space of dimension $2n$ with inner product the real part of the complex inner product. Complex subspaces, regarded as real subspaces, form a subortholattice: if a vector is real-orthogonal to every vector of a complex subspace, testing against their multiples by $i$ also gives complex orthogonality. Thus the two common theories both equal $T_{\mathrm{fin}}$.

\subsection{The Positivstellensatz certificate and proof of Theorem~\ref{thm:transfer}}\label{sec:certificate}
Let $e \in T_{\mathrm{fin}}$ and let $J$ be the ideal of $R = \mathbb{Q}[G, w]$ generated by $\mathcal{E}$. By Lemma~\ref{lem:gram-equiv} and Tarski's transfer principle, the Gram system of $e$ has no solution in any real closed field. To apply Stengle's Positivstellensatz~\cite{Ste74}, \cite[Ch.~4]{BCR98} over the rational coefficient field, consider the preordering of $R/J$ generated by the images of the principal minors $M_I$. If it were proper (that is, did not contain $-1$), it would extend to a prime cone. The support prime ideal of that cone gives an ordered residue domain and hence an ordered fraction field. In its real closure, the images of the indeterminates would satisfy every equation in $\mathcal{E}$ and all $M_I\geq0$. This contradicts the absence of a solution in any real closed field. Consequently $-1$ belongs to the preordering of $R/J$. Lifting back to $R$ gives an identity
\begin{equation}\label{eq:cert}
-1 = j + \sum_S \sigma_S \prod_{I \in S} M_I, \qquad j \in J,
\end{equation}
where $S$ ranges over finite sets of nonempty subsets of $\mathcal{T}$ and each $\sigma_S$ is a finite sum of squares in $R$ (any positive rational coefficient is a sum of at most four squares in $\mathbb{Q}$ and can be absorbed into the squares).

A certificate~\eqref{eq:cert} can be found effectively by enumerating tuples of polynomials in $R$ and checking the polynomial identity. Let $C_e$ be the total number of squares occurring in the $\sigma_S$ of the first certificate found for $e$, and let $C = \max(\{1\} \cup \{C_e : e \in \Delta\})$.

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Let $D \ge 1$, $k = 2^{\lceil \log_2 D \rceil}$, and let $K$ be a field of characteristic $0$ with $s(K) > Ck$. Suppose for contradiction that some $e \in \Delta$ fails in $\mathcal{L}(K^D)$. By Lemma~\ref{lem:witness}, there is a witness $(v_\nu)_{\nu \in \mathcal{T}}$ in $K^D$. Substitute $G_{\mu\nu} = v_\mu \cdot v_\nu$ and $w = q(v_\rho)^{-1}$ (possible by anisotropy) into~\eqref{eq:cert}. Every equation in $\mathcal{E}$ holds, so $j$ evaluates to $0$.

We claim that each $M_I$ evaluates either to $0$ or to a product of nonzero elements of the form $q(u)$ with $u \in K^D$. If $(v_\nu)_{\nu \in I}$ is linearly dependent, then $M_I$ evaluates to $0$. If it is linearly independent, orthogonalize it without normalization by
\[
u_\nu = v_\nu - \sum_{\mu < \nu} \frac{v_\nu \cdot u_\mu}{q(u_\mu)} u_\mu;
\]
the denominators do not vanish by anisotropy. The change of basis is unitriangular, so $M_I$ evaluates to $\prod_{\nu \in I} q(u_\nu)$.

Each nonzero $q(u)$ is a sum of $D \le k$ squares in $K$. By Pfister's theorem, products of such elements with each other and with nonzero squares are again sums of $k$ squares. Hence for every single square $f^2$ occurring in one of the $\sigma_S$, the value of $f^2 \prod_{I \in S} M_I$ is a sum of $k$ squares. Consequently~\eqref{eq:cert} expresses $-1$ as a sum of at most $Ck$ squares in $K$, contradicting $s(K) > Ck$.
\end{proof}

\begin{remark}\label{rem:enlarge}
Let $\Sigma$ be any set of identities valid in $\mathcal{L}(K^D)$ for all fields $K$ of characteristic $0$ and all $D \ge 1$ for which the standard dot product is anisotropic; the equational form of the modular law and the Arguesian law are examples. Then the countermodels in Theorems~\ref{thm:main}, \ref{thm:separation}, and~\ref{thm:height3} satisfy $\Delta \cup \Sigma$ as well, since they are subortholattices of such lattices $\mathcal{L}(K^D)$.
\end{remark}

\section{Fields of large finite level}\label{sec:field}

Let $h \ge 1$ and $n = 2^h + 1$. Put
\begin{equation}\label{eq:field}
\begin{gathered}
F = \mathbb{Q}(t_1, \dots, t_n), \qquad P = \prod_{i=1}^n (1 + t_i^2),\\
Q = \frac{P - 1}{P}, \qquad K_h = F(z), \qquad z^2 = -Q.
\end{gathered}
\end{equation}
In every ordering of $F$ we have $P > 1$ and thus $Q > 0$, so $-Q$ is not a square in $F$ and $K_h$ is a quadratic extension of $F$. Let $\lambda_i = t_i$ for $1 \le i \le n$ and $\lambda_{n+1} = z$. Since $1 + z^2 = 1 - Q = P^{-1}$,
\begin{equation}\label{eq:prod1}
\prod_{j=1}^{n+1} (1 + \lambda_j^2) = 1.
\end{equation}

\begin{proposition}\label{prop:level}
We have $2^h \le s(K_h) < \infty$.
\end{proposition}

\begin{proof}
Expanding~\eqref{eq:prod1} and cancelling $1$ yields a vanishing sum of squares containing the nonzero term $t_1^2$; dividing by $t_1^2$ shows $s(K_h) < \infty$.

For the lower bound, we first show that $Q$ is not a sum of $n - 1$ squares in $F$. Let $x_1, \dots, x_n$ and $\tau$ be indeterminates. The substitution $t_i \mapsto \tau x_i$ defines an embedding of $F$ into the Laurent series field $E((\tau))$ over $E = \mathbb{R}(x_1, \dots, x_n)$, because the lowest homogeneous part of a nonzero polynomial in the $t_i$ remains nonzero. Under this embedding,
\[
Q = \tau^2 (x_1^2 + \dots + x_n^2) + (\text{terms of order} \ge 4).
\]
Suppose $Q = \sum_{j=1}^r f_j^2$ with $f_j \in E((\tau))$. Since $E$ is formally real, the lowest-order terms of the squares $f_j^2$ of minimal order cannot cancel. Hence every $f_j$ has order at least $1$. Comparing coefficients of $\tau^2$ shows that $x_1^2 + \dots + x_n^2$ is a sum of $r$ squares in $E$, so $r \ge n$ by Theorem~\ref{thm:cassels}.

Now suppose $-1 = \sum_{j=1}^r (a_j + b_j z)^2$ with $a_j, b_j \in F$ and $r \le 2^h - 1$. Comparing components in $F$ gives
\[
Q \sum_{j=1}^r b_j^2 = 1 + \sum_{j=1}^r a_j^2.
\]
The right-hand side is nonzero because $F$ is formally real, so $\sum_{j=1}^r b_j^2 \ne 0$ as well. Both sums are sums of $2^h$ squares. By Pfister's theorem, their quotient $Q$ is a sum of $2^h = n - 1$ squares in $F$, a contradiction.
\end{proof}

\section{Godowski laws and height-three countermodels}\label{sec:godowski}

For $L \ge 3$, let $G_L$ be the identity in the variables $V_0, \dots, V_{L-1}$ (subscripts read modulo $L$) given by
\begin{equation}\label{eq:godowski}
\bigwedge_{i=0}^{L-1} (V_{i+1} \to V_i) \le V_0 \to V_1.
\end{equation}
Up to renaming variables, this is the Godowski law of length $L$~\cite{God81,MP00}.

\begin{lemma}\label{lem:godowski}
\begin{enumerate}
\item[(a)] $G_L \in T_{\mathrm{all}}$ for every $L \ge 3$.
\item[(b)] If an ortholattice satisfies $G_{L'}$ and $3 \le L \le L'$, then it satisfies $G_L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $H$ be a real or complex Hilbert space, let $w$ belong to the left-hand side of~\eqref{eq:godowski}, and let $w_i = P_{V_i} w$. By~\eqref{eq:sasaki}, $w_{i+1} \in V_i \cap V_{i+1}$. Since $w - w_i \perp V_i$ and $w - w_{i+1} \perp V_{i+1}$, both differences are orthogonal to $w_{i+1}$, and hence so is $w_i - w_{i+1}$. Therefore
\begin{equation}\label{eq:pythag}
\|w_i\|^2 = \|w_{i+1}\|^2 + \|w_i - w_{i+1}\|^2.
\end{equation}
Going once around the cycle forces all norms to be equal, so $w_i = w_{i+1}$ for all $i$. In particular $w_0 = w_1 \in V_1$, which means $w \in V_0 \to V_1$.

(b) If $L = L'$ the claim is trivial. Assuming $L < L'$, substitute $V_i = V_0$ for $L \le i < L'$ in $G_{L'}$. The terms $V_{i+1} \to V_i$ with $L \le i < L'$ become $V_0 \to V_0 = 1$, and the term with $i = L - 1$ becomes $V_0 \to V_{L-1}$, leaving $G_L$.
\end{proof}

Part~(a) used the order on $\mathbb{R}$ only to deduce from~\eqref{eq:pythag} that the cyclic sequence $w_0, w_1, \dots$ must be constant. Over the non-real field $K_h$, a nonconstant closed walk exists.

\begin{proposition}\label{prop:walk}
Let $K = K_h$ with $h \ge 2$ and $L = 2(n + 1) = 2^{h+1} + 4$. Let $b_0, b_1, b_2$ be the standard basis of $K^3$. There exist vectors $x_0, \dots, x_{L-1} \in K b_1 + K b_2$ such that $G_L$ fails in $\mathcal{L}(K^3)$ at
\begin{equation}\label{eq:planes}
V_i = K(b_0 + x_i) \vee K(b_0 + x_{i+1}), \qquad i \in \mathbb{Z}/L.
\end{equation}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:level}, $s(K)\ge 4$. Thus the dot product on $K^3$ is anisotropic. Let $J$ be the linear map on $K b_1 + K b_2$ with $J b_1 = b_2$ and $J b_2 = -b_1$. Thus $J^2 = -1$ and $x \cdot Jx = 0$. Put $x_0 = b_1$ and, for $j = 1, \dots, n + 1$,
\begin{equation}\label{eq:walk}
x_{2j-1} = (1 + \lambda_j J) x_{2j-2}, \qquad x_{2j} = (1 - \lambda_j J) x_{2j-1} = (1 + \lambda_j^2) x_{2j-2}.
\end{equation}
By~\eqref{eq:prod1}, $x_L = x_0$, so the walk closes and we may read indices modulo $L$. Every step is orthogonal to its starting point:
\begin{equation}\label{eq:ortho-step}
x_i \cdot (x_{i+1} - x_i) = 0, \qquad \text{that is,} \qquad x_i \cdot x_{i+1} = q(x_i).
\end{equation}
Let $u_i = b_0 + x_i$, so $q(u_i) = 1 + q(x_i) \ne 0$, and let $a_i = q(u_i)^{-1} u_i$. Then $b_0 \cdot a_i = q(u_i)^{-1} = q(a_i)$, and by~\eqref{eq:ortho-step},
\[
a_i \cdot a_{i+1} = \frac{1 + q(x_i)}{q(u_i) q(u_{i+1})} = \frac{1}{q(u_{i+1})} = q(a_{i+1}) = b_0 \cdot a_{i+1}.
\]
Hence $b_0 - a_i$ is orthogonal to $a_i$ and to $a_{i+1}$, hence to $V_i$. Since $a_i \in V_i$, we have $P_{V_i} b_0 = a_i$ for all $i \in \mathbb{Z}/L$.

Thus $P_{V_{i+1}} b_0 = a_{i+1} \in V_i$, so $b_0 \in V_{i+1} \to V_i$ for all $i$ by~\eqref{eq:sasaki}, and $b_0$ lies in the left-hand side of~\eqref{eq:godowski}. On the other hand, $P_{V_0} b_0 = a_0$ is a nonzero multiple of $u_0$, and
\[
\det(u_0, u_1, u_2) = \det \begin{pmatrix} 1 & 1 & 0 \\ 1 & 1 & t_1 \\ 1 & 1 + t_1^2 & 0 \end{pmatrix} = -t_1^3 \ne 0,
\]
so $a_0 \notin V_1 = K u_1 + K u_2$. Therefore $b_0 \notin V_0 \to V_1$ and $G_L$ fails.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:height3}]
Let $C$ be the constant of Theorem~\ref{thm:transfer} for $\Delta \subseteq T_{\mathrm{fin}}$, and choose $h \ge 2$ with $2^h > 4C$. For $D = 3$ we have $k = 2^{\lceil \log_2 3 \rceil} = 4$, and $s(K_h) \ge 2^h > 4C$ by Proposition~\ref{prop:level}, so $\mathcal{L}(K_h^3) \models \Delta$. By Proposition~\ref{prop:walk}, $G_{L_0}$ with $L_0 = 2^{h+1} + 4$ fails in $\mathcal{L}(K_h^3)$, and by Lemma~\ref{lem:godowski}(b) all $G_L$ with $L \ge L_0$ fail as well.
\end{proof}

\section{A sublinear-dimensional encoding}\label{sec:six}

Let $h \ge 2$, $L = 2^{h+1} + 4$, and let $x_0, \dots, x_{L-1}$ be the walk of Proposition~\ref{prop:walk}. Write $x_i = \xi_i b_1 + \eta_i b_2$ with $\xi_i, \eta_i \in K_h$. We now produce the planes $V_i$ of~\eqref{eq:planes} by lattice terms from six subspaces of a space of dimension $2d$, where
\begin{equation}\label{eq:md}
m = \lceil \sqrt{2L} \rceil, \qquad d = 2m + 3.
\end{equation}

\subsection{Graph operations}
For a variable $X$, put $Y = X^\perp$ and define the terms
\begin{equation}\label{eq:fwdbwd}
\Fwd_G(B) = ((G \wedge (B \vee Y)) \vee X) \wedge Y, \qquad \Bwd_G(C) = ((G \wedge (C \vee X)) \vee Y) \wedge X.
\end{equation}

\begin{lemma}\label{lem:graph}
Let $Z = X \perp Y$ be finite-dimensional with anisotropic form, let $\Phi \colon X \to Y$ be linear, and let $G = \graph(\Phi) = \{x + \Phi x : x \in X\}$. Then $\Fwd_G(B) = \Phi(B)$ for $B \le X$, and $\Bwd_G(C) = \Phi^{-1}(C)$ for $C \le Y$.
\end{lemma}

\begin{proof}
We have $G \cap (B + Y) = \{x + \Phi x : x \in B\}$. Adding $X$ gives $X + \Phi(B)$, whose intersection with $Y$ is $\Phi(B)$. Similarly, $G \cap (C + X) = \{x + \Phi x : \Phi x \in C\}$, and adding $Y$ and intersecting with $X$ leaves $\Phi^{-1}(C)$.
\end{proof}

\subsection{The six subspaces}
Let $X = K_h^d$ with standard basis $b_0, \dots, b_{d-1}$, let $Y$ be a second copy of $K_h^d$, let $\iota \colon X \to Y$ be the identity map, and let $\sigma \colon X \to X$ be the cyclic shift $\sigma b_i = b_{i+1}$ (subscripts modulo $d$). Set
\[
X_1 = \Span(b_3, \dots, b_{m+2}), \qquad X_2 = \Span(b_{m+3}, \dots, b_{2m+2}).
\]
Since $2L \le m^2$, there is a linear map $M \colon X_1 \to X_2$ whose $m \times m$ matrix contains the $2L$ scalars $\xi_0, \eta_0, \dots, \xi_{L-1}, \eta_{L-1}$ in row-major order, followed by zeros. Define six subspaces of $K_h^{2d} = X \perp Y$ by
\begin{equation}\label{eq:six}
\begin{gathered}
X,\quad E_0 = K_h b_0,\quad G_I = \graph(\iota),\quad G_S = \graph(\iota\sigma),\\
N = K_h(b_0 + \dots + b_{d-1}),\qquad G_M = \{u + Mu : u \in X_1\}.
\end{gathered}
\end{equation}

\begin{proposition}\label{prop:six}
There are lattice terms $W_0, \dots, W_{L-1}$ in six variables, depending only on $h$ and computable from it, such that whenever the dot product on $K_h^{2d}$ is anisotropic, their values at~\eqref{eq:six} are the planes $V_i$ of~\eqref{eq:planes} inside $\Span(b_0, b_1, b_2) \le X$. Consequently, the six-variable identity
\[
g_h \colon \bigwedge_{i \in \mathbb{Z}/L} (W_{i+1} \to W_i) \le W_0 \to W_1
\]
belongs to $T_{\mathrm{all}}$ and, under the stated anisotropy hypothesis, fails in $\mathcal{L}(K_h^{2d})$.
\end{proposition}

\begin{proof}
All steps below are represented by terms in the six variables. By Lemma~\ref{lem:graph}, $\Bwd_{G_I}(\Fwd_{G_S}(E_0)) = K_h \sigma b_0 = K_h b_1$, and iterating this operation yields every coordinate line $K_h b_i$ ($0 \le i < d$). Joins of these lines produce $X_1$, $X_2$, and all coordinate planes.

For $i \ne j$, let $\Pi = K_h b_i \vee K_h b_j$. By Lemma~\ref{lem:sasaki}, $p_\Pi(N) = K_h(b_i + b_j)$, and its orthogonal complement in $\Pi$ is $\Pi \wedge (K_h(b_i + b_j))^\perp = K_h(b_i - b_j)$.

For basis vectors $u \in X_1$ and $v \in X_2$, let $\rho = v \cdot Mu$ be the corresponding matrix entry. Since $G_M \cap (K_h u + X_2) = K_h(u + Mu)$,
\begin{equation}\label{eq:entry}
p_{K_h u \vee K_h v}(G_M \wedge (K_h u \vee X_2)) = K_h(u + \rho v).
\end{equation}
We move entries to other coordinate axes as follows: for any three distinct basis vectors $u, v, w$ of $X$ and any $\rho \in K_h$,
\begin{align}
(K_h(u + \rho v) \vee K_h(u - w)) \wedge (K_h w \vee K_h v) &= K_h(w + \rho v), \label{eq:move1} \\
(K_h(u + \rho v) \vee K_h(v - w)) \wedge (K_h u \vee K_h w) &= K_h(u + \rho w). \label{eq:move2}
\end{align}
Indeed, $\alpha(u + \rho v) + \beta(u - w)$ has no $u$-component precisely when $\beta = -\alpha$, giving $\alpha(w + \rho v)$; similarly, $\alpha(u + \rho v) + \beta(v - w)$ has no $v$-component precisely when $\beta = -\alpha\rho$, giving $\alpha(u + \rho w)$. Both equalities hold also for $\rho = 0$.

Applying~\eqref{eq:entry}, then~\eqref{eq:move1} with $w = b_0$, and then~\eqref{eq:move2} with $w = b_1$ or $w = b_2$ yields terms evaluating to $K_h(b_0 + \xi_i b_1)$ and $K_h(b_0 + \eta_i b_2)$. Then
\[
\begin{aligned}
&(K_h(b_0 + \xi_i b_1) \vee K_h b_2) \wedge
 (K_h(b_0 + \eta_i b_2) \vee K_h b_1)\\
&\hspace{2em}= K_h(b_0 + \xi_i b_1 + \eta_i b_2) = K_h(b_0 + x_i),
\end{aligned}
\]
and the join of two consecutive lines is $V_i$. The terms depend only on the matrix positions, $d$, and $L$, hence only on $h$.

Because $g_h$ is a substitution instance of $G_L$, Lemma~\ref{lem:godowski}(a) implies $g_h \in T_{\mathrm{all}}$. At the subspaces~\eqref{eq:six}, the vector $b_0$ witnesses the failure of $g_h$ exactly as in Proposition~\ref{prop:walk}, since~\eqref{eq:sasaki} depends only on the projections of $b_0$ onto the planes $V_i \le \Span(b_0, b_1, b_2)$ and not on the ambient space.
\end{proof}

\section{An effective three-variable translation preserving countermodels}\label{sec:decoder}

We now define a computable syntactic translation $\tau_r$ from $r$-variable identities to three-variable identities that preserves validity in Hilbert lattices and transports countermodels over anisotropic spaces at a dimensional cost of factor $2r$.

Let $X, G, D_0$ be three variables, put $Y = X^\perp$, and use $\Fwd_G$ and $\Bwd_G$ from~\eqref{eq:fwdbwd}. Define
\begin{equation}\label{eq:alpha}
J_G(C) = X \wedge (\Bwd_G(Y \wedge C^\perp))^\perp, \qquad \alpha(B) = J_G(\Fwd_G(B)),
\end{equation}
and recursively define
\begin{equation}\label{eq:decoder}
\begin{aligned}
C_0 &= B_0 = D_0 \wedge X,\\
C_{i+1} &= C_i \vee \alpha(C_i) &&(0 \le i < r-1),\\
B_{i+1} &= C_{i+1} \wedge C_i^\perp &&(0 \le i < r-1),\\
l_i(F) &= p_{B_{i-1}}(\alpha(F)) &&(1 \le i < r),\\
U_i &= B_i \wedge \Bwd_G((D_0 \wedge Y) \wedge \Fwd_G(B_i))
 &&(0 \le i < r),\\
R_0 &= B_0 \wedge U_0,\\
R_i &= B_0 \wedge (l_1 \circ \dots \circ l_i)(U_i) &&(1 \le i < r).
\end{aligned}
\end{equation}

\begin{definition}\label{def:tau}
For a term $t$ in the variables $y_0, \dots, y_{r-1}$, let $\tau_r(t)$ be the term in $X, G, D_0$ obtained from $t$ by replacing each $y_i$ with $R_i$, the constant $1$ with $B_0$, and each complement $(\cdot)^\perp$ with $B_0 \wedge (\cdot)^\perp$. For an identity $e$ of the form $a = b$, put $\tau_r(e) = (\tau_r(a) = \tau_r(b))$.
\end{definition}

\begin{theorem}\label{thm:translation}
For every $r \ge 1$, the computable translation $\tau_r$ has the following properties:
\begin{enumerate}
\item[(1)] If $e \in T_{\mathrm{all}}$, then $\tau_r(e) \in T_{\mathrm{all}}$; similarly, if $e \in T_{\mathrm{fin}}$, then $\tau_r(e) \in T_{\mathrm{fin}}$.
\item[(2)] Let $K$ be a field of characteristic $0$ and let $d' \ge 1$. If the standard dot product on $K^{2rd'}$ is anisotropic, then
\[
\mathcal{L}(K^{d'}) \not\models e \implies \mathcal{L}(K^{2rd'}) \not\models \tau_r(e).
\]
\end{enumerate}
In particular, $e \in T_{\mathrm{fin}}$ if and only if $\tau_r(e) \in T_{\mathrm{fin}}$.
\end{theorem}

\begin{proof}
(1) Let $H$ be any real or complex Hilbert space, let $X, G, D_0 \in \mathcal{L}(H)$, and let $B_0, R_0, \dots, R_{r-1}$ be the resulting values. Then $R_i \le B_0$ for all $i$. By structural induction, the value of $\tau_r(t)$ in $\mathcal{L}(H)$ equals the value of $t$ in the Hilbert lattice $\mathcal{L}(B_0)$ at $(R_0, \dots, R_{r-1})$, because meets and joins of closed subspaces of $B_0$ are the same in $\mathcal{L}(B_0)$ and $\mathcal{L}(H)$, and $B_0 \wedge A^\perp$ is the orthogonal complement of $A$ in $B_0$. (If $B_0 = \{0\}$, then $\mathcal{L}(B_0)$ is the one-element lattice, in which every identity holds.) Since $B_0$ is a Hilbert space over the same scalar field as $H$, and $\dim B_0 \le \dim H$, both validity-preservation claims follow.

(2) Put $Z = K^{d'}$ and $D = 2r d'$. Suppose $e$ fails in $\mathcal{L}(Z)$ at $A_0, \dots, A_{r-1} \le Z$. Let $X$ and $Y$ be two copies of $Z^r$, so $K^D = X \perp Y$, and identify $Y$ with $X$ when writing maps $X \to Y$ and their adjoints. Let $\varepsilon_i \colon Z \to Z^r$ be the isometric embedding onto the $i$-th block and set $E_i = \varepsilon_i(Z)$ for $0 \le i < r$. Define the truncated shift $S$ by $S \varepsilon_i z = \varepsilon_{i+1} z$ for $i < r - 1$ and $S \varepsilon_{r-1} z = 0$, and let
\[
\Phi = 1 + \frac{1}{2} S, \qquad W = \bigoplus_{i < r} \varepsilon_i(A_i).
\]
The map $\Phi$ is invertible because $S$ is nilpotent. Evaluate~\eqref{eq:alpha} and~\eqref{eq:decoder} at $X$, $G = \graph(\Phi)$, and
\[
D_0 = E_0 \oplus \Phi(W), \qquad \text{where } E_0 \le X \text{ and } \Phi(W) \le Y.
\]
By Lemma~\ref{lem:graph}, $\Fwd_G$ and $\Bwd_G$ act as $\Phi$ and $\Phi^{-1}$. For $C \le Y$,
\[
\Bwd_G(Y \cap C^\perp) = \{x \in X : \Phi x \cdot c = 0 \text{ for all } c \in C\} = X \cap (\Phi^* C)^\perp,
\]
so $J_G(C) = \Phi^*(C)$ and $\alpha(B) = \Phi^* \Phi(B)$. Moreover,
\[
\Phi^* \Phi = 1 + \frac{1}{2}(S + S^*) + \frac{1}{4} S^* S,
\]
where $S^* S$ is the orthogonal projection onto $E_0 + \dots + E_{r-2}$ (the zero subspace when $r=1$). Hence, for $z \in Z$,
\begin{equation}\label{eq:tt}
\Phi^* \Phi \varepsilon_i z = c_i \varepsilon_i z + \frac{1}{2} \varepsilon_{i+1} z + \frac{1}{2} \varepsilon_{i-1} z,
\end{equation}
where $c_i = \frac{5}{4}$ for $i < r - 1$, $c_{r-1} = 1$, and terms with an index outside $\{0, \dots, r - 1\}$ are omitted.

We have $D_0 \cap X = E_0$ and $D_0 \cap Y = \Phi(W)$. By~\eqref{eq:tt} and induction, $C_i = E_0 + \dots + E_i$ and $B_i = E_i$ for all $i < r$. Because $\Phi$ is injective, $\Phi(W) \cap \Phi(E_i) = \Phi(\varepsilon_i(A_i))$, so $U_i = \varepsilon_i(A_i)$. For $A \le Z$ and $1 \le i < r$, the orthogonal projection of $\Phi^* \Phi(\varepsilon_i(A))$ onto $B_{i-1} = E_{i-1}$ is $\varepsilon_{i-1}(A)$ by~\eqref{eq:tt}, so $l_i(\varepsilon_i(A)) = \varepsilon_{i-1}(A)$ by Lemma~\ref{lem:sasaki}. It follows that $R_i = \varepsilon_0(A_i)$ for all $i < r$. As in~(1), the value of $\tau_r(t)$ is $\varepsilon_0$ applied to the value of $t$ at $(A_0, \dots, A_{r-1})$ in $\mathcal{L}(Z)$. Therefore $\tau_r(e)$ fails in $\mathcal{L}(K^D)$.

The final equivalence follows from~(1) and~(2) applied with $K = \mathbb{R}$, since the standard dot product on $\mathbb{R}^{2rd'}$ is always anisotropic.
\end{proof}

\section{Effective non-entailment and separation}\label{sec:proof-main}

For $h \ge 1$, define the three-variable identity
\[
e_h = \tau_6(g_{h+1}),
\]
where $g_{h+1}$ is the six-variable identity of Proposition~\ref{prop:six} and $\tau_6$ is the translation of Section~\ref{sec:decoder}. The sequence $(e_h)_{h \ge 1}$ is computable, and every $e_h$ lies in $T_{\mathrm{all}}^{(3)}$ by Proposition~\ref{prop:six} and Theorem~\ref{thm:translation}(1).

Given $h \ge 1$, let $L(h) = 2^{h+2} + 4$, $m(h) = \lceil \sqrt{2 L(h)} \rceil$, $d(h) = 2 m(h) + 3$, and
\begin{equation}\label{eq:dim-bound}
D(h) = 12 \cdot 2 d(h) = 24\bigl(2 \lceil \sqrt{2^{h+3} + 8} \rceil + 3\bigr) = O(2^{h/2}).
\end{equation}

\begin{proposition}\label{prop:effective-countermodel}
Let $\Delta \subseteq T_{\mathrm{fin}}$ be finite and let $C \ge 1$ be the computable constant of Theorem~\ref{thm:transfer}. For every $h \ge 1$ satisfying $2^{h+1} > 2 C D(h)$ (which holds for all sufficiently large $h$), there is an explicit triple $(X, G, D_0)$ of subspaces of $K_{h+1}^{D(h)}$ generating a modular ortholattice $M_h \le \mathcal{L}(K_{h+1}^{D(h)})$ that satisfies $\Delta$, violates $e_h$, and has a decidable word problem on its three generators.
\end{proposition}

\begin{proof}
Write $d = d(h)$, $D = D(h)$, and $k = 2^{\lceil \log_2 D \rceil} < 2D$. By Proposition~\ref{prop:level} and the hypothesis on $h$,
\[
s(K_{h+1}) \ge 2^{h+1} > 2CD > Ck \ge D > 2d.
\]
Hence the standard dot products on both $K_{h+1}^{2d}$ and $K_{h+1}^D$ are anisotropic, and $\mathcal{L}(K_{h+1}^D) \models \Delta$ by Theorem~\ref{thm:transfer}. By Proposition~\ref{prop:six}, $g_{h+1}$ fails in $\mathcal{L}(K_{h+1}^{2d})$, and by Theorem~\ref{thm:translation}(2), $e_h = \tau_6(g_{h+1})$ fails in $\mathcal{L}(K_{h+1}^D)$ at the explicit triple $(X, G, D_0)$ constructed in the proof of Theorem~\ref{thm:translation}(2). Let $M_h$ be the subortholattice of $\mathcal{L}(K_{h+1}^D)$ generated by $(X, G, D_0)$. Then $M_h$ is a three-generated modular ortholattice satisfying $\Delta$ and violating $e_h$.

For effectiveness, $K_{h+1}$ is finitely generated over $\mathbb{Q}$: elements are represented as $a + bz$ with $a, b \in \mathbb{Q}(t_1, \dots, t_{2^{h+1}+1})$, and the inverse of a nonzero element is $(a - bz)/(a^2 + Q b^2)$, where $a^2 + Q b^2 \ne 0$ since $Q$ is positive in every ordering of $F$. The three generators have explicit finite bases over $K_{h+1}$ computable from $h$. Gaussian elimination computes bases of sums, intersections, and orthogonal complements, and reduced row echelon forms decide equality of terms evaluated at $(X, G, D_0)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:separation}]
Given a finite set $\Delta$ of identities, the algorithm first applies the decision procedure of Lemma~\ref{lem:gram-equiv} to the Gram system of each $e \in \Delta$. If some $e \in \Delta$ has a real solution, the algorithm outputs $e$ together with the computed real algebraic Gram-matrix witness to its failure in $\mathcal{L}(\mathbb{R}^N)$, giving outcome~(a).

Otherwise, by Lemma~\ref{lem:gram-equiv}, $\Delta \subseteq T_{\mathrm{fin}}$. The algorithm then computes the constant $C$ of Theorem~\ref{thm:transfer} by enumerating Positivstellensatz certificates~\eqref{eq:cert} over $\mathbb{Q}$, chooses the least $h \ge 1$ satisfying $2^{h+1} > 2 C D(h)$, and outputs $e_h$ together with the explicit bases over $K_{h+1}$ of the three generators $(X, G, D_0)$ of $M_h$ from Proposition~\ref{prop:effective-countermodel}, giving outcome~(b). By Lemma~\ref{lem:gram-equiv}, outcome~(b) occurs if and only if $\Delta \subseteq T_{\mathrm{fin}}$.
\end{proof}

\begin{remark}\label{rem:room}
The asymptotic argument in Proposition~\ref{prop:effective-countermodel} works for any encoding of the walk of length $L$ by three subspaces of a space of dimension $o(L)$. A dimension linear in $L$ would not suffice, because the constant $C$ of Theorem~\ref{thm:transfer} depends on $\Delta$.
\end{remark}

\section{Two variables and the exact threshold}\label{sec:twovar}

Let $MO_2$ be the six-element ortholattice $\{0, 1, a, a^\perp, b, b^\perp\}$ in which any two distinct elements among $a, a^\perp, b, b^\perp$ have meet $0$ and join $1$. It is classical that the free two-generated orthomodular lattice is $2^4 \times MO_2$ of size $96$~\cite[Ch.~III]{Ber85}, \cite{BK73,Kal83}. We include the short proof of the structure lemma we need.

\begin{lemma}\label{lem:2gen}
Every two-generated orthomodular lattice is isomorphic to a product $B \times Q$, where $B$ is a Boolean algebra of size at most $16$ and $Q$ is a homomorphic image of $MO_2$. In particular, for $k \in \{1, 2\}$, the free $k$-generated orthomodular lattice $F_{\mathsf{OML}}(k)$ is finite.
\end{lemma}

\begin{proof}
Let $L$ be an orthomodular lattice generated by $x$ and $y$. The four elements $x \wedge y$, $x \wedge y^\perp$, $x^\perp \wedge y$, $x^\perp \wedge y^\perp$ are pairwise orthogonal. Each is comparable with $x$ or $x^\perp$ and with $y$ or $y^\perp$, and hence commutes with $x$ and $y$. The set of elements commuting with a given element is a subalgebra, so the four elements and their join $c$ are central in $L$, giving $L \cong [0, c] \times [0, c^\perp]$.

The factor $[0, c]$ is generated by $x \wedge c$ and $y \wedge c$. Since $x$ commutes with each of the four orthogonal elements whose join is $c$, we have $x \wedge c = (x \wedge y) \vee (x \wedge y^\perp)$, and similarly $y \wedge c = (x \wedge y) \vee (x^\perp \wedge y)$. These lie in the Boolean algebra generated by four pairwise orthogonal elements with join $c$, so $[0, c]$ is Boolean of size at most $2^4 = 16$.

In $[0, c^\perp]$, let $x' = x \wedge c^\perp$ and $y' = y \wedge c^\perp$, with relative complements $\overline{x}', \overline{y}'$. The four meets $x' \wedge y'$, $x' \wedge \overline{y}'$, $\overline{x}' \wedge y'$, $\overline{x}' \wedge \overline{y}'$ are $0$ by the choice of $c$, and by De Morgan's laws the four corresponding joins are $c^\perp$. Hence $\{0, c^\perp, x', \overline{x}', y', \overline{y}'\}$ is closed under the operations and is a homomorphic image of $MO_2$. Since every $1$-generated orthomodular lattice is also $2$-generated, $F_{\mathsf{OML}}(k)$ has at most $96$ elements for $k \in \{1, 2\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $T$ be an equational theory with $T_{\mathrm{all}} \subseteq T \subseteq T_{\mathrm{fin}}$.

The implication $\text{(ii)} \Rightarrow \text{(i)}$ is trivial. For $\text{(i)} \Rightarrow \text{(iii)}$, suppose $k \ge 3$ and let $\Delta \subseteq T \subseteq T_{\mathrm{fin}}$ be finite. By Proposition~\ref{prop:effective-countermodel}, for all sufficiently large $h$ there is a modular ortholattice $M_h$ satisfying $\Delta$ and violating $e_h \in T_{\mathrm{all}}^{(3)} \subseteq T^{(k)}$, so $\Delta \not\models T^{(k)}$.

It remains to prove $\text{(iii)} \Rightarrow \text{(ii)}$. Fix $k \in \{1, 2\}$. We first claim that $T^{(k)} = \Id^{(k)}(\mathsf{OML})$. Since every Hilbert lattice is orthomodular, $\Id^{(k)}(\mathsf{OML}) \subseteq T_{\mathrm{all}}^{(k)} \subseteq T^{(k)}$. Conversely, let $e \in T^{(k)} \subseteq T_{\mathrm{fin}}^{(k)}$; then $e$ holds in $\mathcal{L}(\mathbb{R}^2)$. Two distinct nonorthogonal lines in $\mathbb{R}^2$ generate a copy of $MO_2$ in $\mathcal{L}(\mathbb{R}^2)$, so $e$ holds in $MO_2$ and in its subalgebra $\{0, 1\}$. By Lemma~\ref{lem:2gen}, every $k$-generated orthomodular lattice is a product of a finite Boolean algebra (a finite power of $\{0, 1\}$) and a homomorphic image of $MO_2$, so $e$ holds in every $k$-generated orthomodular lattice and hence in all of $\mathsf{OML}$.

Now let $F_k = F_{\mathsf{OML}}(k)$ be the free orthomodular lattice on generators $x_1, \dots, x_k$, and let $\pi$ be the canonical homomorphism from the term algebra on $\{x_1, \dots, x_k\}$ onto $F_k$. Because $\{0, 1\} \in \mathsf{OML}$, the following elements of $F_k$ are pairwise distinct:
\[
\pi(0),\quad \pi(1),\quad \pi(x_1),\quad \dots,\quad \pi(x_k).
\] For each $a \in F_k$, fix a representative term $t_a$ in the variables $x_1, \dots, x_k$ with $\pi(t_a) = a$, choosing $t_{\pi(0)} = 0$, $t_{\pi(1)} = 1$, and $t_{\pi(x_i)} = x_i$ for $1 \le i \le k$. Let $\Delta_k$ be the finite set of $k$-variable identities
\[
\Delta_k = \{\, t_a \wedge t_b = t_{a \wedge b},\; t_a \vee t_b = t_{a \vee b},\; t_a^\perp = t_{a^\perp} : a, b \in F_k \,\}.
\]
Every equation in $\Delta_k$ holds in $F_k$ and hence in $\mathsf{OML}$, so $\Delta_k \subseteq \Id^{(k)}(\mathsf{OML}) = T^{(k)}$.

Let $\mathfrak{A}$ be any algebra in the signature $(0, 1, \wedge, \vee, {}^\perp)$ satisfying $\Delta_k$, and let $\varphi$ be any assignment of $\{x_1, \dots, x_k\}$ into $\mathfrak{A}$, extended to all terms in $x_1, \dots, x_k$. By structural induction on $r$, we have $\varphi(r) = \varphi(t_{\pi(r)})$ for every term $r$ in $x_1, \dots, x_k$: the base cases hold by the choice of representatives, and the inductive steps follow immediately from the equations in $\Delta_k$. Now let $(s = u) \in T^{(k)} = \Id^{(k)}(\mathsf{OML})$, without loss of generality written in variables among $x_1, \dots, x_k$. Then $\pi(s) = \pi(u)$ in $F_k$, so $t_{\pi(s)}$ and $t_{\pi(u)}$ are identical terms, giving $\varphi(s) = \varphi(t_{\pi(s)}) = \varphi(t_{\pi(u)}) = \varphi(u)$. Thus $\Delta_k \models T^{(k)}$.

The final statement of Theorem~\ref{thm:main} is Proposition~\ref{prop:effective-countermodel}.
\end{proof}

\section{Further consequences and open questions}\label{sec:questions}

We first deduce Corollary~\ref{cor:chain}.

\begin{proof}[Proof of Corollary~\ref{cor:chain}]
We define a strictly increasing computable sequence $h_1 < h_2 < \dots$ recursively. For the base step, apply Proposition~\ref{prop:effective-countermodel} to $\Delta_0 = \varnothing$ (with $C = 1$) and let $h_1$ be the least positive integer with $2^{h_1 + 1} > 2 D(h_1)$; then $M_{h_1} \in \mathsf{MOL}$ violates $e_{h_1}$. Given $h_1 < \dots < h_n$, put $\Delta_n = \{e_{h_1}, \dots, e_{h_n}\} \subseteq T_{\mathrm{all}} \subseteq T_{\mathrm{fin}}$. Let $C_n$ be the constant computed from $\Delta_n$ by Theorem~\ref{thm:transfer}, and let $h_{n+1} > h_n$ be the least integer with $2^{h_{n+1} + 1} > 2 C_n D(h_{n+1})$. By Proposition~\ref{prop:effective-countermodel}, $M_{h_{n+1}}$ belongs to $\mathsf{MOL}(\Delta_n) \setminus \mathsf{MOL}(\Delta_n \cup \{e_{h_{n+1}}\})$. Setting $f_n = e_{h_n}$ yields the desired computable sequence.
\end{proof}

The following observation identifies a necessary cardinality feature of the modular countermodels.

\begin{proposition}\label{prop:finiteMOL}
The common equational theory of the finite modular ortholattices is precisely $\Id(\mathcal{L}(\mathbb{R}^2))$. In particular, every finite modular ortholattice satisfies $T_{\mathrm{fin}}$ and hence $T_{\mathrm{all}}$.
\end{proposition}

\begin{proof}
By the finite modular ortholattice structure theorem recorded in~\cite[Fact~6.4 and its proof]{Her22}, each finite nontrivial modular ortholattice is a finite direct product of factors of height at most two. Each factor is either the two-element algebra or a finite height-two ortholattice, in which proper nonzero elements form complementary pairs of atoms. Such a factor embeds into $\mathcal{L}(\mathbb{R}^2)$ by assigning the atoms to distinct lines in complementary pairs of perpendicular lines. There are arbitrarily many such pairs of lines in the real plane. Products preserve identities, and the trivial algebra satisfies all identities. Thus any identity valid in $\mathcal{L}(\mathbb{R}^2)$ holds in all finite modular ortholattices.

Conversely, any failure of an identity in $\mathcal{L}(\mathbb{R}^2)$ is witnessed by a finite assignment. Include its distinct line values, their perpendicular lines, and the two bounds. The resulting finite set of subspaces is closed under meet, join, and orthocomplementation because distinct lines meet at zero and span the plane. It is a finite modular ortholattice and witnesses the same failure. This proves the asserted equality of equational theories. By definition $T_{\mathrm{fin}}\subseteq\Id(\mathcal{L}(\mathbb{R}^2))$.
\end{proof}

\begin{corollary}\label{cor:infinite}
Every $M_h$ constructed in Proposition~\ref{prop:effective-countermodel} is countably infinite and has minimum number of generators equal to three.
\end{corollary}

\begin{proof}
It violates the identity $e_h\in T_{\mathrm{all}}$, so Proposition~\ref{prop:finiteMOL} rules out finiteness. The algebra is generated by three elements in a finite signature and is therefore at most countable. If it were generated by at most two elements, Lemma~\ref{lem:2gen} would make it finite. Thus exactly three generators are required.
\end{proof}

Note that Corollary~\ref{cor:chain} yields a computable strictly descending chain of varieties, rather than a fully independent family in the stronger sense that $\{f_j : j \ne i\} \not\models_{\mathsf{MOL}} f_i$ for every $i$. This motivates the second of the following questions, whose status is not settled by the present construction.

\begin{question}\label{q:height}
Does there exist a fixed integer $d$ such that for every finite $\Delta \subseteq T_{\mathrm{fin}}$ there is a three-generated modular ortholattice of height at most $d$ satisfying $\Delta$ and violating some three-variable identity in $T_{\mathrm{all}}$?
\end{question}

Our constructions achieve height $3$ when the number of variables is unrestricted (Theorem~\ref{thm:height3}), and height at most $D(h) = O(\sqrt{L(h)})$ when restricted to three variables.

\begin{question}\label{q:independent}
Is there a computable family $(f_n)_{n \ge 1}$ of three-variable identities in $T_{\mathrm{all}}$ that is independent over $\mathsf{MOL}$, in the sense that $\{f_j : j \ne i\} \not\models_{\mathsf{MOL}} f_i$ for every $i \ge 1$?
\end{question}

\end{document}